\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,xurl}
\usepackage[authoryear,round]{natbib}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Prescribed pairs of three-primary Tate-Shafarevich groups on marked cubic twists, after Koymans-Smith, Wu-Zhu and Frei-Tinkova},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Fable 5.2 (Anthropic) at effort max},pdfsubject={Cubic isogenies and prescribed Tate-Shafarevich groups},pdfkeywords={elliptic curves, cubic twists, Cassels-Tate pairing, Tate-Shafarevich groups}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Frob}{\operatorname{Frob}}

\newcommand{\inv}{\operatorname{inv}}
\newcommand{\cts}{\mathrm{cts}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{mainthm}{Theorem}

\title{Prescribed pairs of three-primary Tate--Shafarevich groups on marked cubic twists, after Koymans--Smith, Wu--Zhu and Frei--Tinkov\'a}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\Claude Fable 5.2 (Anthropic) at effort max}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct marked cubic twists whose two three-isogenous curves have prescribed full three-primary Tate--Shafarevich groups $(\Z/3)^{2n}$ and $(\Z/3)^{2m}$, for every $m\ge n\ge0$, in ranks one and two. The marked points give bases after completion at three, exact localization maps and explicit genus-one representatives of every nonzero primary class. The parameter counts are $\gg H^2/(\log H)^3$ in rank one and $\gg H/(\log H)^6$ in rank two. Using Koymans--Smith's and Wu--Zhu's governing comparisons and Frei--Tinkov\'a's prime counts, we add an independent constant-character block to prescribe both groups simultaneously; Wu--Zhu already gives the rank-two case $n=0$. An exact paired-defect formula determines the full primary groups.
\end{abstract}

\section{Main theorems and their arithmetic meaning}
\label{sec-selmer-main}

We prescribe simultaneously the full three-primary Tate--Shafarevich
groups of two three-isogenous cubic twists, with rank one or two,
marked completed bases and exact localization images at three,
extending the classical construction of arbitrarily large three-primary
Tate--Shafarevich groups in this cubic-twist family by \citet{Cassels1964}.
The governing-pairing method of
\citet[\S4.1 and Proposition~4.1]{KS2024}, and its product-twist form in
\citet[Lemma~6.2 and Corollary~6.3]{WuZhu2026}, provide the starting point.
Theorem~\ref{thm-selmer-main-rankone} constructs quantitative rank-one
families with both primary groups prescribed and with an exact marked
three-adic basis. Theorem~\ref{thm-selmer-main-ranktwo} extends the
rank-two construction of \citet[Theorems~A and~B]{WuZhu2026} to simultaneous
nonzero primary groups on the two curves. The new ingredient is a second,
independent governing block for the constant-character descent. Both
constructions give explicit genus-one failures of the Hasse principle.

Theorem~\ref{thm-selmer-main-descent} gives the complete classical descent
matrices and an exact formula for the defect remaining after the first
pairings. This separates the computation of three-torsion from the
determination of the full primary groups. The prime counts use the
unconditional Artin-symbol theorem of
\citet[Theorem~1.4 and Corollary~1.6]{FT2025}; no Riemann hypothesis is
needed for that theorem or for its applications here.

For $D\in\Q^\times$, set
\begin{equation}\label{eq-selmer-curves}
 A_D:y^2=x^3+16D^2,\qquad C_D:y^2=x^3-432D^2.
\end{equation}
The curve $C_D$ is the Jacobian of $u^3+v^3=D$, with the rational
point at infinity as origin. Let $\phi:A_D\to C_D$ be the
three-isogeny with kernel generated by $T_D=(0,4D)$, and let
$\psi:C_D\to A_D$ be its dual. Our convention is
\[
 S_\phi(D)=\Sel^\phi(A_D/\Q)\subset H^1(\Q,\F_3),\qquad
 S_\psi(D)=\Sel^\psi(C_D/\Q)\subset\Q^\times/\Q^{\times3}.
\]
Thus the Sha quotients of these groups are respectively
$\Sha(A_D)[\phi]$ and $\Sha(C_D)[\psi]$. Put
$s_\phi=\dim S_\phi$ and $s_\psi=\dim S_\psi$.
The completion $E(\Q)^{\wedge3}$ means
$\varprojlim_a E(\Q)/3^aE(\Q)$.

The marked family comes from $D=\lambda(\lambda-1)$ and
\begin{equation}\label{eq-selmer-marked-point}
 P_\lambda=(4D,4D(2\lambda-1)),\qquad
 \lambda\in\Q\setminus\{0,1\}.
\end{equation}
Replacing $D$ by a rational cube multiple gives isomorphic curves.
The positive cube-free integer representative for
$\lambda=a/b$ in lowest terms, $b>0$, is the cube-free part of
$|ab(a-b)|$. The height is $H(a/b)=\max(|a|,b)$.

\begin{mainthm}[Marked rank one with prescribed primary groups]
\label{thm-selmer-main-rankone}
Let $m\geq n\geq0$. Choose distinct primes $q_1,\ldots,q_{2m}$
such that
\begin{equation}\label{eq-selmer-fixed-primes}
 \begin{aligned}
 q_i&\equiv1\pmod9 &&(1\leq i\leq2n),\\
 q_i&\equiv8\pmod9 &&(2n<i\leq2m),
 \end{aligned}
 \qquad
 q_j\in(\F_{q_i}^{\times})^3
 \quad(i\leq2n,\ j\ne i).
\end{equation}
Such lists exist. Set $D=\prod_iq_i$, with $D=1$ for an empty
list, $d=30$ and $c=Dd^3$. There are a fixed Galois extension
$\mathcal H/\Q$ and fixed conjugacy classes in it, specified in
Definition~\ref{def-selmer-artin-prescription}, for which
$\gg_D B^2/(\log B)^3$ pairs $0<a,b\leq B$ satisfy
\begin{equation}\label{eq-selmer-three-primes}
 \begin{gathered}
 (p_1,p_2,p_3)=(a,b,ca+b)\text{ are distinct primes in those classes},\\
 a\equiv b\equiv11\pmod{90},\qquad a\equiv b\equiv1\pmod D.
 \end{gathered}
\end{equation}
For each such pair put $k=Dp_1p_2p_3$. Then
\begin{equation}\label{eq-selmer-rankone-primary}
 \rk A_k(\Q)=\rk C_k(\Q)=1,\qquad
 \Sha(A_k)[3^\infty]\simeq(\Z/3)^{2n},\qquad
 \Sha(C_k)[3^\infty]\simeq(\Z/3)^{2m}.
\end{equation}
Moreover $s_\phi(k)=2n$, $s_\psi(k)=2m+2$, and the marked
parameter and its normalized point are
\begin{equation}\label{eq-selmer-rankone-marked}
 \lambda=\frac{p_3}{b},\qquad
 \lambda(\lambda-1)=k\left(\frac d b\right)^3,\qquad
 P=\left(\frac{4kd}{b},4k\left(\frac{2p_3}{b}-1\right)\right).
\end{equation}
They give the exact completed bases
\begin{equation}\label{eq-selmer-rankone-bases}
 A_k(\Q)^{\wedge3}=\Z_3P\oplus\langle T_k\rangle,\qquad
 C_k(\Q)^{\wedge3}=\Z_3\phi P.
\end{equation}
These are also $H^1_\cts(\Q,T_3A_k)$ and
$H^1_\cts(\Q,T_3C_k)$. Localization on the first group is an
isomorphism onto $A_k(\Q_3)$. Localization on the second is
injective with image $C_{k,1}(\Q_3)$, the formal subgroup of a
minimal equation, and cokernel $(\Z/3)^2$.

The resulting distinct square-free twists and distinct marked parameters
satisfy
\begin{equation}\label{eq-selmer-rankone-count}
 \#\{k\leq X\}\gg_D\frac{X^{2/3}}{(\log X)^3},\qquad
 \#\{H(\lambda)\leq H\}\gg_D\frac{H^2}{(\log H)^3}.
\end{equation}
Every nonzero class of the second primary group has an identified
genus-one model
\begin{equation}\label{eq-selmer-main-diagonal}
 V^3-d_e^2U^3-8kd_eW^3=0,\qquad
 d_e=\prod_{i=1}^{2m}q_i^{e_i},\quad 0\ne e\in\F_3^{2m}.
\end{equation}
For the first primary group the corresponding models are
\begin{equation}\label{eq-selmer-main-normcubic}
 27kZ^3+N_{L_e/\Q}(U\theta+V\sigma\theta)=0,
 \qquad 0\ne e\in\F_3^{2n},
\end{equation}
where $\chi_e=\sum e_i\chi_{q_i}$, $L_e$ is its cyclic cubic
field, $\chi_e(\sigma)=1$, and $0\ne\theta\in L_e$ has trace
zero. Each model is everywhere locally soluble and has no rational
point. Opposite vectors give inverse Jacobian identifications on the
same underlying curve.
\end{mainthm}

The adjective ``marked'' matters: a rank-one twist need not have
$P_\lambda$ as a three-adic generator. Theorem~\ref{thm-selmer-main-rankone}
prescribes both primary groups and controls that index at the same time.
It proves a quantitative family of failures of the Hasse principle for
explicit genus-one curves.

Here is the precise fixed Artin input to the theorem. The nilpotent group
$N_r\rtimes\langle\iota\rangle$ and the multiplicative governing field $H^-$
below follow \citet[Lemma~6.1, pp.~8--9]{WuZhu2026}, after
\citet[\S4.1, p.~28]{KS2024}; we adjoin the constant-character governing
field $H^+$ and radical-complement prescriptions $Z^\pm$. For
$r\geq0$ write
\begin{equation}\label{eq-selmer-N-group}
 N_r=\F_3^r\times\F_3^{\binom r2},\qquad
 (v,z)(w,z')=(v+w,z+z'+(v_iw_j)_{i<j}).
\end{equation}
The involution $\iota(v,z)\iota^{-1}=(-v,z)$ is an automorphism.

\begin{definition}[The fixed governing fields and prime classes]
\label{def-selmer-artin-prescription}
Put $r=2m$, $u=2n$, and $K=\Q(\zeta_3)$. On $G_{\Q,S}$,
$S=\{\infty\}\cup\{p:p\mid3D\}$, let $f_i$ be the
Kummer cocycle of $q_i$, using real cube roots. Choose cochains
$h^-_{ij}$ with $dh^-_{ij}=f_i\smile f_j$. Let $H^-$ be the
extension defined by the homomorphism
$(f_i,-h^-_{ij},\varepsilon)$ to $N_r\rtimes\langle\iota\rangle$,
where $\varepsilon$ is the cyclotomic character. For $r=0$ take
$H^-=K$. For the conductor-$q_i$ characters $\chi_i$,
$1\leq i\leq u$, choose supported cochains
$dh^+_{ij}=\chi_i\smile\chi_j$ and let $H^+$ be defined by
$(\chi_i,-h^+_{ij})$ with group $N_u$; take $H^+=\Q$ if $u=0$.
Lemma~\ref{lem-selmer-supported-governing} proves that these choices exist
with the stated full groups. Set $\mathcal H=H^-H^+$.

Let $B^-$ and $B^+$ be the alternating matrices obtained by multiplying
the two Cassels--Tate pullbacks at $D$, on these ordered classes, by
three. Choose an alternating form $Z^\pm$ nondegenerate on
$\operatorname{rad}B^\pm$ and zero on a nondegenerate complement;
its upper-triangular entries define an element of the corresponding
centre in \eqref{eq-selmer-N-group}. The classes for $p_1,p_2,p_3$ are
the conjugacy classes of
\begin{equation}\label{eq-selmer-artin-prescription}
 \begin{array}{c|cc}
 &H^-&H^+\\\hline
 p_1&(0,Z^-)\iota&(0,Z^+)\\
 p_2,p_3&\iota&1.
 \end{array}
\end{equation}
The definition permits any of the indicated cochain and symplectic
choices; it requires no guessed value of a reference pairing.
\end{definition}

Our second theorem records the finite descent without discarding its
embeddings. At a prime $p\equiv1\pmod3$, choose a primitive root
$g_p$ and define $\chi_p$ on units by
$x^{(p-1)/3}=g_p^{\chi_p(x)(p-1)/3}\pmod p$. At three put
\begin{equation}\label{eq-selmer-unit-character}
 \chi_3(\pm1)=0,\qquad\chi_3(\pm2)=1,\qquad\chi_3(\pm4)=2
 \quad\text{modulo }9.
\end{equation}
Write $h_3(x)=(v_3(x)\bmod3,\chi_3(x3^{-v_3(x)}))$ and set
\begin{equation}\label{eq-selmer-local-three}
 \begin{array}{c|c}
 h_3(D)=(a,b)&L_3(D)\\\hline
 (0,0)&0\\
 (0,b),\ b\ne0&\langle(0,1)\rangle\\
 (1,b)&\F_3^2\\
 (2,b)&\langle(2,b)\rangle.
 \end{array}
\end{equation}

\begin{mainthm}[The two matrices and their exact paired defect]
\label{thm-selmer-main-descent}
Let $D>1$ be positive and cube-free, $e_p=v_p(D)$ for $p\mid D$.
The group $S_\psi(D)$ is the kernel on
$v=(v_p)_{p\mid D}\in\F_3^{\{p:p\mid D\}}$, embedded as
$t=\prod_{p\mid D}p^{v_p}$, of
\begin{equation}\label{eq-selmer-psi-rows}
 e_p\sum_{q\mid D,\ q\ne p}v_q\chi_p(q)
 -v_p\chi_p(D/p^{e_p})=0\quad(p\mid D,\ p\equiv1\pmod3),
 \qquad h_3(t)\in L_3(D).
\end{equation}
For $S_\phi(D)$ the candidate characters are $\chi_3$ of
conductor nine and $\chi_q$ for $q\mid D$, $q\equiv1\pmod3$.
Write their coefficient vector as $(c_q)$, with the index three
denoting conductor nine. The full embedded group is given by
\begin{align}
 &\sum_qc_q\chi_q(p)=0
 &&(p\mid D,\ p\equiv2\pmod3),\label{eq-selmer-phi-inert}\\
 &e_p\sum_{q\ne p}c_q\chi_q(p)-c_p\chi_p(D/p^{e_p})=0
 &&(p\mid D,\ p\equiv1\pmod3),\label{eq-selmer-phi-split}\\
 &v\sum_{q\ne3}c_q\chi_q(3)-w c_3=0
 &&((v,w)\text{ in a basis of }L_3(D)).\label{eq-selmer-phi-three}
\end{align}
There are no additional local equations. When $D=1$ the same matrix
description gives $S_\psi=0$, $S_\phi=\langle\chi_3\rangle$;
both curves have rank zero and trivial three-primary Sha.

For $D>1$, let $t_\phi,t_\psi$ be the ranks of the alternating
pullbacks of the Cassels--Tate pairings to $S_\phi,S_\psi$.
Then
\begin{equation}\label{eq-selmer-full-selmer-dimensions}
 \dim\Sel_3(A_D)=s_\phi+s_\psi-t_\psi,\qquad
 \dim\Sel_3(C_D)=s_\phi+s_\psi-t_\phi-1.
\end{equation}
If $U=s_\phi+s_\psi-1-t_\phi-t_\psi$ and $r=\rk A_D(\Q)$,
then
\begin{align}\label{eq-selmer-exact-defect}
 U-r={}&\dim\im\bigl(\phi:\Sha(A_D)[3]\longrightarrow\Sha(C_D)[3]\bigr)
 \notag\\[-2pt]
 &+\dim\im\bigl(\psi:\Sha(C_D)[3]\longrightarrow\Sha(A_D)[3]\bigr).
\end{align}
Equality $U=r$ holds exactly when $\Sha(A_D)[3^\infty]$ is
killed by $\phi$ and $\Sha(C_D)[3^\infty]$ is killed by $\psi$.
In that case these are finite elementary groups of dimensions
$t_\phi,t_\psi$, and the pullback radicals are the rational
isogeny Kummer images. No finiteness hypothesis on Sha is required.
\end{mainthm}

The matrix description is classical isogeny descent;
\citet[\S3, p.~5]{ER2004} gives both nullspaces in cubic-residue
coordinates, following \citet{Selmer1951} (see also \citet{Satge1986}).
The diagonal Kummer models are also the
specialization of \citet[Definition~1.3 and Theorem~3.1]{CP2015}.\footnote{In the verification on p.~8 of that preprint, the numerator of the final fraction equated to $y^2$ must be $(uX^3-u^{-1}Y^3)^2$. The preceding difference-of-squares identity supplies the missing square; the stated theorem is unchanged.}
The exact defect distinguishes the isogeny kernels from the full primary groups and gives the equality criterion used in both constructions.

\begin{mainthm}[Rank two with simultaneous prescribed primary groups]
\label{thm-selmer-main-ranktwo}
Let $m\ge n\ge0$, let $r=2m$, $u=2n$, and choose distinct
primes $q_1,\ldots,q_r$ with
$q_i\equiv1\pmod9$ for $i\le u$, $q_i\equiv8\pmod9$ for
$i>u$, and $q_j\in(\F_{q_i}^{\times})^3$ whenever
$i\le u$ and $j\ne i$. Put $D=\prod_iq_i$ and $c=54000D$.
Use the fields $H^-,H^+$ and central elements $Z^-,Z^+$
of Definition~\ref{def-selmer-artin-prescription}, and put
\[
 \widetilde H^-=H^-(\sqrt[3]{2},\sqrt[3]{3}),\qquad
 \widetilde{\mathcal H}=\widetilde H^-H^+.
\]
Over $K=\Q(\zeta_3)$, write the two added Kummer coordinates
as $(e_2,e_3)\in\F_3^2$. There are
$\gg_D B^2/(\log B)^6$ pairs $0<a,b\le B$ for which
\begin{equation}\label{eq-selmer-six-primes}
 \begin{gathered}
 (p_1,p_2,p_3,p_4,p_5,p_6)
   =(a,b,ca+b,ca-b,2ca-b,(c/2)a-b)\\
 \text{are distinct positive primes},\qquad
 a\equiv41,\quad b\equiv31\pmod{90},\qquad
 a\equiv b\equiv1\pmod D,
 \end{gathered}
\end{equation}
and their Artin conjugacy classes are represented by
\begin{equation}\label{eq-selmer-ranktwo-artin}
 \begin{array}{c|cc}
 &\widetilde H^-&H^+\\ \hline
 p_2&((0,Z^-),1,0)&(0,Z^+)\\
 p_3&((0,0),0,1)&1\\
 p_1,p_4,p_5,p_6&\iota&1.
 \end{array}
\end{equation}
In the first two rows the involution coordinate is trivial;
in the last row all Kummer and central coordinates are zero.

For every such pair, set $k=D\prod_{j=1}^6p_j$. Then
\begin{equation}\label{eq-selmer-ranktwo-primary}
 \rk A_k(\Q)=\rk C_k(\Q)=2,\quad
 \Sha(A_k)[3^\infty]\simeq(\Z/3)^{2n},\quad
 \Sha(C_k)[3^\infty]\simeq(\Z/3)^{2m}.
\end{equation}
The two isogeny Selmer dimensions are $s_\phi=2n$ and
$s_\psi=2m+3$. For
\begin{equation}\label{eq-selmer-ranktwo-pairs}
 \begin{aligned}
 u_P&=-ca p_3/60,& v_P&=p_4p_6/30,\\
 u_Q&=-p_4p_5/60,& v_Q&=bp_3/60,
 \end{aligned}
\end{equation}
define
$R(u,v)=(4k/v,\,4k(2u+v)/v)$, and put
$P=R(u_P,v_P)$, $Q=R(u_Q,v_Q)$. These give bases
\begin{equation}\label{eq-selmer-ranktwo-bases}
 \begin{aligned}
 A_k(\Q)^{\wedge3}&=\Z_3P\oplus\Z_3Q\oplus\langle T_k\rangle,\\
 C_k(\Q)^{\wedge3}&=\Z_3\phi P\oplus\Z_3\phi Q.
 \end{aligned}
\end{equation}
They also identify the corresponding absolute groups
$H^1_\cts(\Q,T_3A_k)$ and $H^1_\cts(\Q,T_3C_k)$.
The first localization map is surjective onto $A_k(\Q_3)$;
the second has image $C_{k,1}(\Q_3)$ and cokernel
$(\Z/3)^2$. Both kernels are free of rank one.

The point $P$ is the normalized marked point for
\begin{equation}\label{eq-selmer-ranktwo-lambda}
 \lambda=-\frac{bp_5}{p_4p_6},\qquad
 \lambda(\lambda-1)=k\left(\frac{30}{p_4p_6}\right)^3.
\end{equation}
The distinct twists and parameters satisfy
\begin{equation}\label{eq-selmer-ranktwo-count}
 \#\{k\le X\}\gg_D\frac{X^{1/3}}{(\log X)^6},\qquad
 \#\{H(\lambda)\le H\}\gg_D\frac{H}{(\log H)^6}.
\end{equation}
The fixed classes $\prod_iq_i^{e_i}$ and
$\sum_{i\le u}e_i\chi_{q_i}$ identify all nonzero primary
classes with the diagonal and norm cubics
\eqref{eq-selmer-main-diagonal} and \eqref{eq-selmer-main-normcubic},
respectively, with this value of $k$.
\end{mainthm}
The marked bases are bases after completion at three; they need not be integral Mordell--Weil bases.

The proof uses the moving-prime coordinates for the rational points and the fixed-prime coordinates for both pairings. Supported cup-product primitives produce two disjoint governing fields, so their central Frobenius coordinates can be prescribed independently. Adding an alternating form on each reference radical makes both fixed blocks nondegenerate, irrespective of the reciprocity sign. The prime-count theorem supplies compatible tuples. Equality in the paired rank bound then determines both full primary groups; the formal parameters and translation cocycles give the marked local maps and torsors.

\section{The isogenies and the complete local descent}
\label{sec-selmer-descent}

This section proves the matrix part of Theorem~\ref{thm-selmer-main-descent}
and fixes the Kummer and pairing conventions used in the construction.
The isogenies on \eqref{eq-selmer-curves} are
\begin{align}
 \phi(x,y)&=\left(\frac{x^3+64D^2}{x^2},
             \frac{y(x^3-128D^2)}{x^3}\right),\label{eq-selmer-isogeny-phi}\\
 \psi(x,y)&=\left(\frac{x^3-1728D^2}{9x^2},
             \frac{y(x^3+3456D^2)}{27x^3}\right).
 \label{eq-selmer-isogeny-psi}
\end{align}
They extend across their displayed poles. Substitution proves the
target equations, and the addition law gives $\psi\phi=[3]$.
The kernels are respectively the constant group generated by $T_D$
and $\mu_3$. On $u^3+v^3=D$, the coordinates
$X=12D/(u+v)$ and $Y=36D(u-v)/(u+v)$ give $C_D$.

The rational three-torsion antecedent is
\citet[Lemma~2.1, p.~5]{CP2015}. The following calculation also
excludes higher three-power torsion for these particular curves.

\begin{lemma}[Rational three-primary torsion]
\label{lem-selmer-rational-three-torsion}
For every positive cube-free integer $D$, the three-primary torsion
of $A_D(\Q)$ is $\langle T_D\rangle$. For $D>1$,
$C_D(\Q)[3]=0$. When $D=1$ the latter group has order three,
generated by $(12,36)$.
\end{lemma}
\begin{proof}
The three-division polynomials, with their factor three removed,
are $x(x^3+64D^2)$ and $x(x^3-1728D^2)$. For $D>1$ the
nonzero factors have no rational root: at a divisor of $D$
their cube valuations would be $2$ or $4$ modulo three.
The roots $x=0$ give $\pm T_D$ on $A_D$ and no rational
point on $C_D$. If $D=1$, the extra candidate $x=-4$ on $A_1$
requires $y^2=-48$; $x=12$ on $C_1$ gives $y=\pm36$.

On $y^2=x^3+b$ the triplication identity is
\begin{equation}\label{eq-selmer-triplication}
 x([3]R)=\frac{x(R)^9-96b x(R)^6+48b^2x(R)^3+64b^3}
 {9x(R)^2(x(R)^3+4b)^2}.
\end{equation}
Indeed $\psi_3=3x(x^3+4b)$, $\psi_2=2y$, and
$\psi_4=4y(x^6+20bx^3-8b^2)$; expanding
$x\psi_3^2-\psi_4\psi_2$ gives the numerator. If $[3]R=\pm T_D$,
the denominator is nonzero and $u=x(R)^3/(16D^2)$ satisfies
\begin{equation}\label{eq-selmer-third-torsion-cubic}
 u^3-96u^2+48u+64=0.
\end{equation}
Modulo five its values at $0,1,2,3,4$ are $4,2,4,1,4$,
so the cubic is irreducible. A rational $R$ would make $u$
rational. This excludes nine-torsion, and a multiple reduces
every higher three-power order to nine.
\end{proof}

\subsection{The multiplicative Kummer map}

The divisor of $y-4D$ is $3(T_D)-3(O)$. This gives
\begin{equation}\label{eq-selmer-delta-map}
 \delta(O)=1,\quad\delta(T_D)=D^{-1},\quad\delta(-T_D)=D,
 \quad\delta(x,y)=y-4D\quad(x\ne0)
\end{equation}
modulo cubes, over $\Q$ or a completion. The exceptional
value at $-T_D$ is $-8D$, hence $D$ modulo cubes; the value
at $T_D$ is its inverse. The cover for a class $t$ is
\begin{equation}\label{eq-selmer-diagonal-descent}
 V^3-t^2U^3-8DtW^3=0.
\end{equation}
In the chart $W=1$ the map is $(x,y)=(UV,tU^3+4D)$;
the identities $(y-4D)(y+4D)=x^3$ and $y+4D=V^3/t$
verify it. The map extends to the projective curves, so its
local solubility is equivalent to membership in the local
Kummer image. Substitution in \eqref{eq-selmer-marked-point} gives
\begin{equation}\label{eq-selmer-marked-kummer}
 \delta(P_\lambda)=[\lambda(\lambda-1)^2].
\end{equation}

\begin{lemma}[Every local image]\label{lem-selmer-local-images}
Let $D$ be positive and cube-free. For $p\mid D$, $p\ne3$,
the image of $\delta:A_D(\Q_p)\to\Q_p^\times/\Q_p^{\times3}$
is the line generated by $D$. At three it is $L_3(D)$ in
\eqref{eq-selmer-local-three}. Away from $3D$ it is the unramified
subgroup, and the real image is trivial.
\end{lemma}
These local three-isogeny Kummer images are classical in cubic descent
\citep{Selmer1951,Satge1986} and are summarized in
\citet[\S3, p.~5]{ER2004}. The factorization
$(y-4D)(y+4D)=x^3$ determines the bad-prime images away from three.
At three, normalize the diagonal cubic by cube factors and lift its
primitive zeros modulo $27$; this gives every entry of the local table.
\begin{proof}
Suppose first $p\ne2,3$ divides $D$, and put $e=v_p(D)$.
For $k=v_p(y-4D)$ there are three possibilities. If $k<e$,
both factors $y\pm4D$ have valuation $k$, and their ratio is a
principal unit, hence a cube. Their product is a cube, so their
common cube class has square one and is trivial. If $k>e$,
then $[y+4D]=[8D]=[D]$, whence $[y-4D]=[D]^{-1}$.
If $k=e$, the other factor must have valuation greater than $e$;
otherwise the product has valuation $2e$, not divisible by three.
Now $[y-4D]=[-8D]=[D]$. The image is contained in the line,
and $-T_D$ supplies its generator. At $p=2\mid D$ the local
cube-class group has order three and is already generated by $D$.

Here is an exact finite verification at three. For
$\sum A_ix_i^3=0$, remove cube factors from the coefficients so
their valuations lie in $\{0,1,2\}$. If these valuations
are distinct, the least valuation among nonzero terms is unique
and no local point exists. Otherwise choose a repeated valuation
$r$, divide by $3^r$, and absorb powers $3^{3j}$ into the
variables to make the new coefficient valuations lie in
$\{0,1,2\}$. At least two coefficients are now units. A primitive
zero must have a unit variable at a unit coefficient: if all those
variables were divisible by three, the remaining term could not
cancel them, whether or not its variable was a unit.

Normalize one such variable to one. The cube residues modulo $27$ are
\[
 \mathcal C=\{0,\pm1,\pm8,\pm10\}.
\]
The exact test is
\begin{equation}\label{eq-selmer-local27-test}
 \exists j\ (3\nmid A_j),\quad \exists c_i\in\mathcal C\ (i\ne j):
 \qquad A_j+\sum_{i\ne j}A_ic_i\equiv0\pmod{27}.
\end{equation}
Necessity follows by reduction. For sufficiency, choose integer
cube roots of the $c_i$ modulo $27$ and vary the coordinate
initially equal to one. The polynomial value has valuation at
least three and its derivative valuation one. The strict
Hensel inequality $3>2$ supplies a zero in $\Q_3$.

Apply the test to $(-t^2,1,-8Dt)$ for
$D=3^a2^b$, $t=3^v2^w$, $a,b,v,w\in\{0,1,2\}$.
The complete result, giving the allowed pairs $(v,w)$, is
\[
\begin{array}{c|ccc}
 &b=0&b=1&b=2\\\hline
 a=0&\{(0,0)\}&\{(0,0),(0,1),(0,2)\}&\{(0,0),(0,1),(0,2)\}\\
 a=1&\F_3^2&\F_3^2&\F_3^2\\
 a=2&\{(0,0),(1,0),(2,0)\}&
       \{(0,0),(1,2),(2,1)\}&\{(0,0),(1,1),(2,2)\}.
\end{array}
\]
Each entry is obtained from the seven residues in
\eqref{eq-selmer-local27-test} after the stated coefficient normalization.
The table treats all eighty-one pairs of local classes and is
precisely \eqref{eq-selmer-local-three}.

For the remaining primes use $y_0^2+Dy_0=x_0^3$, with
$(x,y)=(4x_0,8y_0+4D)$. Its discriminant is $-27D^4$.
Away from $3D$ it has good reduction and the isogeny degree
is prime to the residue characteristic. Reduction and the
formal group give the unramified Kummer image, which in
multiplicative coordinates is the unit subgroup. Finally
$\R^\times=\R^{\times3}$.
\end{proof}

\begin{proof}[Proof of the matrix assertions in Theorem~\ref{thm-selmer-main-descent}]
The unramified conditions force every valuation outside $3D$
to be divisible by three. If $3\nmid D$, the table at three
also forces its valuation to vanish modulo three. Since $-1$
is a cube, every candidate therefore has a unique expression
$\prod_{p\mid D}p^{v_p}$ modulo cubes.

At a split prime $p\mid D$, the coordinates of the candidate
are $(v_p,\sum_{q\ne p}v_q\chi_p(q))$. Membership in the
line through $(e_p,\chi_p(D/p^{e_p}))$ is exactly
\eqref{eq-selmer-psi-rows}. At an inert prime that line is the whole
one-dimensional local group. The three-adic condition is the
remaining part of \eqref{eq-selmer-psi-rows}.

Local Tate duality identifies the Kummer images of dual
isogenies as exact annihilators: use compatibility of the
connecting maps with the finite-module and elliptic-curve
pairings in \citet[I.2.3 and I.3.4--3.5]{Milne2006}.
The global characters unramified away from $3D$ are generated
by the conductor-nine character and the conductor-$q$ characters
at split divisors of $D$. The degree-three part of the
Kronecker--Weber description has one such character at each
$q\equiv1\pmod3$, and one at three; higher prime powers
give no additional character of order three.

The local component of $\chi_q$ at $p\ne q$ has value
$v_p(x)\chi_q(p)$. At its own conductor prime its value on
a unit is $-\chi_q(x)$ and its value on the uniformizer is
zero, the sign being fixed by the product formula. Pairing
these characters with $D$ gives \eqref{eq-selmer-phi-inert} and
\eqref{eq-selmer-phi-split}; pairing with a basis of $L_3(D)$ gives
\eqref{eq-selmer-phi-three}. The unramified conditions annihilate
one another elsewhere, so there are no omitted rows.

If $D=1$, the multiplicative space is zero and $L_3=0$,
whereas the conductor-nine character survives. The two Kummer
sequences and the isogeny index formula below give rank zero.
Both isogeny Sha kernels consequently vanish, and their
composition is multiplication by three, so both full primary
groups vanish as well.
\end{proof}

\section{The first pairings and the full primary groups}
\label{sec-selmer-pairings}

The two first pairings measure exactly the loss between the
isogeny rank bound and the rank. We specify the descent inputs
before proving the defect formula.

\begin{lemma}[Kummer dimensions and the first-pairing bound]
\label{lem-selmer-pairing-rank-bound}
For $D>1$ put $a=\dim\Sha(A_D)[\phi]$,
$b=\dim\Sha(C_D)[\psi]$ and $r=\rk A_D(\Q)$. Then
\begin{equation}\label{eq-selmer-a-b-dimensions}
 a+b=s_\phi+s_\psi-r-1,\qquad
 r\leq s_\phi+s_\psi-1-t_\phi-t_\psi.
\end{equation}
The bound $r\leq s_\phi+s_\psi-1$ holds also at $D=1$.
Equality in this latter bound makes both full primary groups zero.
\end{lemma}
\begin{proof}
Let $q_\phi=\dim C_D(\Q)/\phi A_D(\Q)$ and
$q_\psi=\dim A_D(\Q)/\psi C_D(\Q)$. The rational sequence
induced by $\psi\phi=[3]$ gives the isogeny index formula
$q_\phi+q_\psi=r+1$, since $|A_D[\phi](\Q)|=3$ and
$|C_D[\psi](\Q)|=1$; see also
\citet[Introduction, p.~2]{VBF2018}.
The Selmer exact sequences give $a=s_\phi-q_\phi$ and
$b=s_\psi-q_\psi$. Rational Kummer images lie in the
pairing radicals, so $t_\phi\leq a$ and $t_\psi\leq b$.
This proves the formulas. Equality in the bound without
pairings makes both isogeny Sha kernels zero. If an element
on either side is killed by three, its image under the
isogeny lies in the opposite kernel. Thus it too is zero.
Every nonzero primary element has a nonzero multiple of order
three, proving the last assertion.
\end{proof}

\begin{proposition}[Full-three lifts and dimensions]
\label{prop-selmer-pairing-termination}
For $D>1$, every class in $S_\psi(D)$ lifts to $H^1(\Q,A_D[3])$ and every class in $S_\phi(D)$ lifts to $H^1(\Q,C_D[3])$. The first-pairing ranks give \eqref{eq-selmer-full-selmer-dimensions}, without assuming finiteness of Sha or knowing the rational rank.
\end{proposition}
\begin{proof}
The lifting assertion is \citet[Lemma~1.1]{VBF2018}; in the present two coefficient modules its argument is as follows.
The obstruction to lifting an isogeny Selmer class to the
full three-torsion module is locally zero, because local
rational points supply full Kummer lifts. For the $\mu_3$
obstruction module, Brauer--Hasse--Noether kills the global
obstruction. For the constant module, first restrict to
$K=\Q(\zeta_3)$, apply that theorem, and corestrict;
multiplication by two is injective on the three-torsion.
The precise local-global statement is
\citet[VIII.4.2, p.~241]{MilneCFT2020}.

The image of the full-three Selmer group in the opposite
isogeny Selmer group is exactly its first-pairing radical
\citep[Introduction, equation~(2)]{VBF2018}. The initial term
for $A_D$ is zero, since $C_D[\psi](\Q)=0$; for $C_D$
it is $A_D[\phi](\Q)/\psi C_D[3](\Q)$ of dimension one,
by Lemma~\ref{lem-selmer-rational-three-torsion}. Dimensions in the
two exact sequences give \eqref{eq-selmer-full-selmer-dimensions}.
\end{proof}

\begin{proof}[Proof of the defect assertion in Theorem~\ref{thm-selmer-main-descent}]
Continue with $a,b,r$ as in \eqref{eq-selmer-a-b-dimensions}.
The full Kummer sequences give
\[
 \dim\Sha(A_D)[3]=a+b-t_\psi,\qquad
 \dim\Sha(C_D)[3]=a+b-t_\phi.
\]
The kernels of $\phi$ and $\psi$ on these groups have
dimensions $a,b$, so their image dimensions are $b-t_\psi$
and $a-t_\phi$. Their sum is $U-r$, proving
\eqref{eq-selmer-exact-defect}.

If $U=r$, both nonnegative image dimensions vanish. Hence
$a=t_\phi$, $b=t_\psi$, and the entire three-torsion on
each side equals its isogeny kernel with a nondegenerate
restricted Cassels--Tate form. If $x$ had order nine, then
$3x\ne0$ would lie in this three-torsion, but for every
element $y$ of that three-torsion,
\[
 \langle3x,y\rangle=\langle x,3y\rangle=0.
\]
This contradicts nondegeneracy. A multiple reduces any higher
order to nine, so the full primary group equals its
three-torsion. It is finite because the isogeny Selmer group
is finite. The same argument excludes nonzero divisible
primary subgroups.

Conversely, if the full primary groups are killed by the
respective isogenies, both images in \eqref{eq-selmer-exact-defect}
vanish, so $U=r$. Rational Kummer images always lie in the
pullback radicals. Nondegeneracy of the Sha quotient under
equality gives the reverse inclusion.
\end{proof}

\begin{proposition}[Absolute Tate-module cohomology in positive rank]
\label{prop-selmer-absolute-cohomology}
For an elliptic curve $E/\Q$ of positive rational rank,
$T_3H^1(\Q,E)=T_3\Sha(E)$. If $T_3\Sha(E)=0$, then
\begin{equation}\label{eq-selmer-absolute-completion}
 E(\Q)^{\wedge3}=H^1_\cts(\Q,T_3E).
\end{equation}
In particular finite $\Sha(E)[3^\infty]$ suffices.
\end{proposition}
\begin{proof}
The equality of maximal divisible subgroups in positive
algebraic rank is \citet[Theorem~A(3)]{CS2013}. A compatible
sequence of three-power division points in a torsion abelian
group lies in its maximal divisible subgroup; taking Tate
modules gives the first assertion. Inverse limits of the
Kummer sequences give
\[
 0\longrightarrow E(\Q)^{\wedge3}
 \longrightarrow H^1_\cts(\Q,T_3E)
 \longrightarrow T_3H^1(\Q,E)\longrightarrow0.
\]
The rational quotient transition maps are surjective and
the finite torsion terms satisfy the Mittag--Leffler
condition, so there is no inverse-limit correction.
\end{proof}
\section{Supported governing extensions}
\label{sec-selmer-governing}

This section constructs the two finite extensions in
Definition~\ref{def-selmer-artin-prescription} with no auxiliary
ramification. The support matters because the local twisting
comparison must account for every ramified place.

\paragraph{Source of the ramification method.}
\citet[Lemma~6.1, pp.~8--9]{WuZhu2026} removes auxiliary inertia by cubic
Dirichlet characters when constructing the governing extension. We
isolate the supported-inflation statement below and then apply that
method to both coefficient blocks, with the disjointness needed for
simultaneous prescriptions.

\begin{lemma}[Supported inflation]\label{lem-selmer-supported-inflation}
If $S$ is a finite set of rational places containing three and
infinity, inflation
\[
 H^2(G_{\Q,S},\F_3)\longrightarrow H^2(G_\Q,\F_3)
\]
is injective, for the trivial coefficient module $\F_3$.
\end{lemma}
\begin{proof}
Put $N=\ker(G_\Q\to G_{\Q,S})$. Suppose a normalized
two-cocycle on the quotient becomes $db$ on $G_\Q$.
For $n\in N$, normalization gives
$b(gn)=b(g)+b(n)$ and $b(ng)=b(n)+b(g)$.
Thus $b|_N$ is a conjugation-invariant homomorphism.

For $q\notin S$, its restriction to inertia factors through
the tame three-primary quotient: wild inertia is pro-$q$.
Conjugation by Frobenius multiplies that quotient by $q$,
so invariance forces the restriction to vanish unless
$q\equiv1\pmod3$. In the latter case the space of possible
restrictions is one-dimensional and is generated by the
cubic Dirichlet character of conductor $q$. Only finitely
many inertia restrictions of $b$ are nonzero: a continuous
map from a profinite group to a finite set factors through
a finite quotient, and its finite extension is ramified at
only finitely many primes.

Subtract the finite sum of conductor-$q$ characters cancelling
these restrictions. This changes neither $db$ nor its values
as a two-cocycle. The new $b|_N$ vanishes on all inertia
outside $S$, hence on their closed normal closure, which is
$N$. The identity $b(gn)=b(g)$ now makes $b$ descend to
$G_{\Q,S}$. The original cocycle was already a coboundary
there.
\end{proof}

\begin{lemma}[The two supported extensions]
\label{lem-selmer-supported-governing}
Let $D>1$ be positive and cube-free, and
$S=\{\infty\}\cup\{p:p\mid3D\}$. Independent classes
$d_1,\ldots,d_r\in S_\psi(D)$ give a finite Galois extension
$H^-/\Q$, unramified outside $3D$, of group
$N_r\rtimes\langle\iota\rangle$. Its abelian quotient over
$K=\Q(\zeta_3)$ is the radical extension
$K(\sqrt[3]{d_1},\ldots,\sqrt[3]{d_r})$.
Independent characters $\chi_1,\ldots,\chi_u\in S_\phi(D)$
give a totally real Galois extension $H^+/\Q$, unramified
outside $3D$, of group $N_u$, whose abelian quotient is their
compositum of cyclic cubic fields. The coordinate homomorphisms
are those in Definition~\ref{def-selmer-artin-prescription}.
\end{lemma}
Local isotropy and global reciprocity kill the
pairwise cup products. Supported inflation supplies primitives without
new ramification, and commutators determine the full central extension.
\begin{proof}
We first show that each pairwise cup vanishes. At a finite
place containing $\mu_3$, necessarily $p\equiv1\pmod3$,
the multiplicative local Selmer image is a line: at bad
primes this is Lemma~\ref{lem-selmer-local-images}, and at good
primes it is the unramified line. The cup of two elements
of a line is zero because degree-one cup products are
alternating in characteristic three. The opposite local
Selmer image is its annihilator in a two-dimensional space,
hence is also a line and has the same property. At a place
not containing $\mu_3$, local finite-module duality gives
$H^2(\Q_p,\F_3)=0$, since its dual is $\mu_3(\Q_p)$.
This includes three. Real cohomology with three-torsion
coefficients vanishes too.

Identify $\mu_3\otimes\mu_3$ with $\F_3$ after fixing
$\zeta_3$. Restriction to $K$ converts either cup into a
Brauer class. It is zero at all places, and hence globally
by Brauer--Hasse--Noether. Restriction followed by
corestriction is multiplication by two, so each cup was
already zero over $\Q$. All classes are unramified outside
$S$; Lemma~\ref{lem-selmer-supported-inflation} now gives primitives
on $G_{\Q,S}$, rather than only on the absolute group.

Choose real cube roots of the $d_i$ and write their cocycles
additively as $f_i$, with cyclotomic character $\varepsilon$.
For $dh_{ij}=f_i\smile f_j$ and $z_{ij}=-h_{ij}$ one has
\[
 z_{ij}(gh)=z_{ij}(g)+z_{ij}(h)
                   +f_i(g)\varepsilon(g)f_j(h).
\]
Together with $f_i(gh)=f_i(g)+\varepsilon(g)f_i(h)$,
this is exactly the law of $N_r\rtimes C_2$ in
\eqref{eq-selmer-N-group}. Real cube roots give $f_i(\iota)=0$;
the coboundary equation at $(\iota,\iota)$ gives
$2h_{ij}(\iota)=0$, so $h_{ij}(\iota)=0$ as well.
The continuous homomorphism thus defines the required
finite extension, with its asserted ramification support.

The classes $d_i$ remain independent over $K$: if a rational
product becomes a cube in $K$, its norm makes its square a
rational cube, whence the product itself is a cube. The
image over $K$ therefore surjects onto $\F_3^r$.
Commutators of lifts of the coordinate vectors have central
coordinates $v_iw_j-w_iv_j$; these generate every coordinate
of $\F_3^{\binom r2}$. The image is all of $N_r$.
Complex conjugation gives the full semidirect product.

For the constant characters use
$dh_{ij}=\chi_i\smile\chi_j$ and $z_{ij}=-h_{ij}$.
There is no cyclotomic factor in their multiplication law.
Independence gives the full first-coordinate quotient, and
the same commutator calculation gives the full group $N_u$.
Its odd order forces complex conjugation to be trivial, so
the extension is totally real.
\end{proof}

\section{The multi-prime Cassels--Tate comparison}
\label{sec-selmer-comparison}

We now prove the comparison under exactly the local triviality
hypotheses used for the prime tuples. It is the cochain method
of \citet[Proposition~4.1]{KS2024}. The direct product-twist
construction on the multiplicative block is developed in
\citet[Lemma~6.2 and Corollary~6.3]{WuZhu2026}.
We give the full calculation in both isogeny directions,
including the second governing block and its compatibility
with the first.

\begin{proposition}[Comparison in both isogeny directions]
\label{prop-selmer-pairing-comparison}
Let $d_i\in S_\psi(D)$ and $\chi_j\in S_\phi(D)$ be the
independent classes of Lemma~\ref{lem-selmer-supported-governing}.
Let $t>0$ be cube-free and prime to $6D$, a local cube at
every prime dividing $6D$. Suppose every $d_i$ is a cube
in $\Q_p$ and every $\chi_j$ is zero on $G_{\Q_p}$ for
every $p\mid t$. They then lie in the corresponding Selmer
groups at both $D$ and $Dt$.

Write $\Theta_n^\psi,\Theta_n^\phi$ for the pullbacks of
Cassels--Tate to these fixed subspaces. There are fixed
$\epsilon_\psi,\epsilon_\phi\in\F_3^\times$, determined
only by the coefficient, Weil-pairing and reciprocity
conventions, such that
\begin{align}
 \Theta_{Dt}^\psi(d_i,d_j)-\Theta_D^\psi(d_i,d_j)
 &=\frac{\epsilon_\psi}{3}
       \sum_{p\mid t}v_p(t)(z_p^-)_{ij},\label{eq-selmer-psi-comparison}\\
 \Theta_{Dt}^\phi(\chi_i,\chi_j)-\Theta_D^\phi(\chi_i,\chi_j)
 &=\frac{\epsilon_\phi}{3}
       \sum_{p\mid t}v_p(t)(z_p^+)_{ij}.
       \label{eq-selmer-phi-comparison}
\end{align}
Here $z_p^+$ is the central coordinate of Frobenius in
$H^+$. In $H^-$, a split Frobenius is central and its
coordinate is $z_p^-$; an inert Frobenius is conjugate to
$(0,z_p^-)\iota$. Equivalently, $z_p^-$ is half the central
coordinate of its square. The formulas are independent of
the supported primitives used to define the fields.
\end{proposition}
Following the cochain method of Koymans--Smith
and its product-twist form of Wu--Zhu, compare the two torsion extensions
using the same underlying module. Their changes have a supported
primitive, so the common unrestricted primitive cancels. Local invariants
then read off the central Frobenius coordinates; at inert primes the
coordinate is half the centre of Frobenius squared.
\begin{proof}
At the old primes, a local cube root of $t$ identifies the
curves and their isogeny Kummer images. At a new prime the
fixed classes are zero. Elsewhere all local conditions are
unramified, and the real condition has no three-primary
content. This proves the common-Selmer assertion.

We give the cochain calculation for both directions at once.
Let $V$ denote $\mu_3$ for the multiplicative direction and
$\F_3$ for the constant direction, and let
$W=\Hom(V,\mu_3)$. The relevant full-torsion sequences are
\begin{equation}\label{eq-selmer-torsion-extensions}
 \begin{array}{ll}
 0\longrightarrow\F_3\longrightarrow A_n[3]
       \longrightarrow\mu_3\longrightarrow0,&V=\mu_3,\\
 0\longrightarrow\mu_3\longrightarrow C_n[3]
       \longrightarrow\F_3\longrightarrow0,&V=\F_3.
 \end{array}
\end{equation}
Their extension characters, in $H^1(\Q,\mu_3)$, are the
class of $n^2$. One can see the first directly from the
nonrational torsion point
$(-4\alpha^2,4n\sqrt{-3})$, $\alpha^3=n$: changing
$\alpha$ by $\zeta_3$ changes its lift of the quotient by
twice the corresponding multiple of $T_n$. The second is
the same calculation for coefficient $-432n^2$; its character
is $[-27n^2]=[n^2]$. These are also the explicit module
sequences in \citet[Section~4.1]{KS2024}. In particular the
change from $n=D$ to $Dt$ is $2\chi_t$ in both cases.

Fix an abelian-group section $s_n:V\to E_n[3]$ in the
appropriate line of \eqref{eq-selmer-torsion-extensions}. The
algebraic twist isomorphism identifies the underlying
sequences and their Weil pairings. Accordingly, the induced
trilinear coefficient map
$\mu_3\otimes V\otimes V\to\mu_3$ differs from our chosen
scalar identification by one fixed nonzero scalar $\kappa$.
It is the same at every place and for every pair of indices.

Represent two fixed classes by cocycles $f,g$ with values in
$V$. Choose at each relevant place a full local point-Kummer
lift $\Phi_{n,v}$ of $f$. In the Weil-pairing definition of
Cassels--Tate, choose a global two-cochain $e_n$ such that
\[
 de_n=d(s_nf)\smile g.
\]
Such a cochain exists: a global full-torsion lift of $f$,
whose existence was proved in
Proposition~\ref{prop-selmer-pairing-termination}, differs from
$s_nf$ by a $W$-valued one-cochain; its cup with $g$ gives
the required primitive. The pairing is
\begin{equation}\label{eq-selmer-CT-cochain}
 \Theta_n(f,g)=\sum_v\inv_v
 \bigl((s_nf-\Phi_{n,v})\smile g-e_n\bigr).
\end{equation}
All terms here are local Brauer classes. Replacing $e_n$
by another primitive changes the terms by a global Brauer
class, whose invariant sum is zero. This also follows from
\citet[Definition~1.2]{VBF2018} and the cochain formulation
in the proof of \citet[Proposition~4.1]{KS2024}.

Let $z=-h$ be the central cochain for this pair, so
$dz=-f\smile g$. The cup differential gives
\begin{equation}\label{eq-selmer-triple-primitive}
 d(\chi_t\smile z)=\chi_t\smile f\smile g.
\end{equation}
Since the torsion extension changes by $2\chi_t$, we may
choose, under the preceding identification,
\[
 e_{Dt}=e_D+2\kappa\,\chi_t\smile z.
\]
Its coboundary is the required one. A different choice
changes only a global Brauer class and has no effect on
the sum. We do not require the common primitive $e_D$ to
be unramified outside the old and new places. Its possible
auxiliary ramification cancels in $e_{Dt}-e_D$, which is
the displayed supported cup product.

At an old place choose the embedding of the radical of $t$
so that $\chi_t$ is the zero local cocycle. The twist
isomorphism carries $\Phi_{D,v}$ to $\Phi_{Dt,v}$, so the
local terms in \eqref{eq-selmer-CT-cochain} agree. At a new place
choose embeddings for which all the fixed $f_i$ are zero
cocycles. This is automatic at split primes, since their
cube roots lie locally in the ground field. At inert primes
the locally trivial cocycles are coboundaries and a common
conjugation in the radical quotient removes them. For
constant characters, local triviality is already equality
of cocycles to zero. At each new place we may therefore
take $\Phi_{n,v}=0$. At a place outside the old and new
sets, the torsion modules, the fixed classes, $\chi_t$,
and $z$ are unramified. The local point-Kummer lifts can
also be taken unramified, since the curves have good
reduction and the residue characteristic is not three.
After the common $e_D$ cancels, the difference of the
two local terms is therefore an unramified Brauer
class, whose invariant is zero. This argument concerns
the difference and makes no unramifiedness assertion
about either individual primitive.
Subtracting \eqref{eq-selmer-CT-cochain} now
gives the local sum of $-2\kappa\,\chi_t\smile z$ at
the new primes. Since $-2=1$ in $\F_3$, reciprocity gives
\[
 \inv_p(\chi_t\smile z)
       =\pm\frac{v_p(t)z(\Frob_p)}3.
\]
The single Artin-convention sign combined with $\kappa$
is $\epsilon_\psi$ or $\epsilon_\phi$, proving the formulas.

For clarity, the inert normalization is intrinsic to the
rational conjugacy class. From \eqref{eq-selmer-N-group},
\[
 ((v,z)\iota)^2=(0,2z-B(v,v)),\qquad
 B(v,v)=(v_iv_j)_{i<j}.
\]
Conjugation can remove $v$, since multiplication by two is
invertible. The square is central, and the centre is fixed
by the whole group; hence the resulting coordinate is
$z_p^-=(2z-B(v,v))/2$. In $H^+$ Frobenius itself is
central, including at primes inert in $K$, and no half-square
normalization occurs.

Finally, changing a supported primitive adds a global
$\F_3$-character $\eta$ unramified outside $3D$.
The change in the asserted sum is the sum of local invariants
of $\chi_t\smile\eta$. Its old-place terms vanish because
$t$ is a local cube; away from the old and new places it is
unramified. Global reciprocity therefore makes the new-place
sum zero, as required.
\end{proof}

\section{The three-prime rank-one family}
\label{sec-selmer-rankone}

We prove Theorem~\ref{thm-selmer-main-rankone}, retaining the marked
point throughout the descent. Its local image and the torsor
models are proved in the two following subsections.

The fixed-prime choices use Chebotarev's theorem in
\citet[V, Theorem~3.23, p.~164; VIII, Theorem~7.4, pp.~259--260]{MilneCFT2020}.
The moving-prime patterns use the stronger simultaneous counting
input of Frei--Tinkov\'a, after the compatibility checks below.

The three moving primes
supply the rational Kummer classes and the fixed primes carry both
pairings. Independent central prescriptions make the fixed blocks
nondegenerate. Frei--Tinkov\'a's theorem then counts the compatible
prime tuples.
\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-rankone}]
Write $r=2m$, $u=2n$. To construct the fixed primes, first
choose the inert primes $q\equiv8\pmod9$. Inductively choose
each split prime to split completely in the cube-root
splitting fields of every preceding prime and to be one
modulo nine and every preceding split prime. These are
identity conditions in a fixed compositum, so Chebotarev
supplies infinitely many choices. Splitting makes every
preceding prime a cube modulo the new prime; the congruence
conditions make the new prime a cube modulo each preceding
split prime. This proves \eqref{eq-selmer-fixed-primes}.

At the base twist $D$ the classes $[q_i]$ belong to
$S_\psi(D)$. At a split fixed prime the other factors are
cubes and the local line is generated by that prime. At an
inert fixed prime it is the entire local group. At three
every $q_i$ is a cube, and all other conditions are
unramified. The first $u$ conductor-$q_i$ characters also
belong to $S_\phi(D)$: they vanish on the other fixed
primes by the mutual cube condition; at their own prime the
other factors are cubes and their uniformizer value is zero.
At three, $D\equiv1\pmod9$, so the local $\psi$-Kummer image
is zero. Its annihilator is the entire local character space,
which contains the restrictions of the conductor-$q_i$ characters. Valuations prove independence of the multiplicative
classes, and ramification proves independence of the characters.

If $m=n=0$, take $H^-=K$, $H^+=\Q$ and empty pairing
matrices directly. Otherwise apply
Lemma~\ref{lem-selmer-supported-governing}.
The two fields
$H^-$ and $H^+$ are disjoint over $\Q$. Indeed a common
Galois quotient has odd order. Any homomorphism from
$N_r\rtimes\langle\iota\rangle$ to an odd-order group
kills $\iota$. It then kills each coordinate generator
$x_i=(e_i,0)$ because $\iota x_i\iota^{-1}=x_i^{-1}$,
and kills their commutators, which generate the centre.
It is therefore trivial. The maximal abelian subfield of
their compositum is exactly
\begin{equation}\label{eq-selmer-governing-abelian}
 \mathcal H^{\rm ab}=K\prod_{i=1}^{u}L_{q_i}.
\end{equation}
This also covers the empty cases with the conventions in
Definition~\ref{def-selmer-artin-prescription}.

Every alternating form on an even-dimensional space has an
even-dimensional radical and a nondegenerate complement.
The forms $Z^\pm$ in that definition therefore exist, and
both $B^\pm+Z^\pm$ and $B^\pm-Z^\pm$ are nondegenerate:
on the complement they equal $B^\pm$, and on the radical
they equal $\pm Z^\pm$. Thus the prescriptions
\eqref{eq-selmer-artin-prescription} do not require choosing the
sign in Proposition~\ref{prop-selmer-pairing-comparison}.

We next check all consequences for a qualifying prime tuple.
Its moving primes are $2\pmod9$ and $1\pmod D$, while
$D\equiv1\pmod9$. Hence $k$ is square-free, prime to six,
and $k\equiv-1\pmod9$. For $S_\psi(k)$ the candidate
space has $r+3$ prime coordinates. At a fixed split prime,
all other factors are cubes and the complete row vanishes,
including its own-prime coefficient. The inert bad primes
give no equation. At three the image is zero; the fixed
columns are local cubes and the three moving columns have
the same nonzero unit coordinate. The entire nonzero matrix is
\begin{equation}\label{eq-selmer-rankone-psi-matrix}
 [\,0_{1\times r}\mid1\quad1\quad1\,].
\end{equation}
Thus $s_\psi=r+2$. The opposite candidates are the $u$
fixed characters and the conductor-nine character. All
fixed characters survive: the mutual residue conditions
handle the fixed primes, and the moving primes are one
modulo their conductors. At three there is no restriction.
At a moving prime the fixed characters vanish but the
conductor-nine character is nonzero. Consequently
\begin{equation}\label{eq-selmer-rankone-phi-space}
 S_\phi(k)=\langle\chi_{q_1},\ldots,\chi_{q_u}\rangle.
\end{equation}

Set $u_0=Dd^2a$, $v_0=b/d$. Then
$u_0+v_0=p_3/d$ and $u_0v_0(u_0+v_0)=k$.
Substitution gives the point $P$ in \eqref{eq-selmer-rankone-marked}.
Its two rational Kummer classes are
\begin{equation}\label{eq-selmer-rankone-Kummer-rows}
 \delta(-T_k)=[k],\qquad
 y(P)-4k=(2d)^3D^2a^2p_3,\qquad
 \delta(P)=[D^2a^2p_3].
\end{equation}
Their moving-prime rows are $(1,1,1)$ and $(2,0,1)$.
They are independent and their span meets the fixed-prime
subspace only in zero. Lemma~\ref{lem-selmer-rational-three-torsion}
therefore makes $P$ nontorsion. These two rows and the $r$
fixed classes exhaust $S_\psi(k)$. Finally
$\lambda(\lambda-1)=ca p_3/b^2=k(d/b)^3$, and scaling
$P_\lambda$ by $(d/b)^2,(d/b)^3$ gives precisely $P$.

Put $t=p_1p_2p_3$. It is a local cube at every divisor
of $6D$: at the fixed primes it is one modulo that prime;
at three it is $-1\pmod9$; at two every unit is a cube.
At each new prime the fixed multiplicative classes are
unit cubes because the prime is inert, and the fixed
characters are locally zero by their conductor congruences.
Proposition~\ref{prop-selmer-pairing-comparison} applies in both
directions. Only $p_1$ contributes a nonzero central
coordinate. In the first field
$((0,Z^-)\iota)^2=(0,2Z^-)$, so its normalized coordinate
is $Z^-$. The reference blocks become
$B^-+\epsilon_\psi Z^-$ and $B^++\epsilon_\phi Z^+$,
both nondegenerate. Their ranks are $r,u$.

Lemma~\ref{lem-selmer-pairing-rank-bound} gives rational rank at
most $(r+2)+u-1-r-u=1$, and the point gives equality.
The complete isogeny Sha kernels consequently have
dimensions $r,u$ and nondegenerate forms. The exact defect
theorem makes the full primary groups the elementary groups
in \eqref{eq-selmer-rankone-primary}.
The rational $\phi$ quotient has dimension zero, so
$C_k(\Q)=\phi A_k(\Q)$ and $\psi C_k(\Q)=3A_k(\Q)$.
The two rational rows in \eqref{eq-selmer-rankone-Kummer-rows}
are therefore a basis modulo three. Finite generation gives
\eqref{eq-selmer-rankone-bases}. Proposition~\ref{prop-selmer-absolute-cohomology}
gives the absolute-cohomology assertion. The fixed subspaces
map bijectively to the two primary groups, so the torsor
construction in Proposition~\ref{prop-selmer-identified-torsors}
gives \eqref{eq-selmer-main-diagonal}--\eqref{eq-selmer-main-normcubic}.

It remains to produce and count the prime tuples. Work on
the CRT lattice modulo $M=90D$ imposed by \eqref{eq-selmer-three-primes}.
The three affine forms have pairwise independent linear
parts. At a prime dividing $M$ their values are fixed units.
At a prime $\ell\nmid M$, the three prohibited values are
three distinct lines through the origin in $\F_\ell^2$;
their complement has exactly $(\ell-1)(\ell-2)>0$ elements.
Thus there is no fixed prime divisor. All three forms are
positive on a fixed two-dimensional cone. By
\eqref{eq-selmer-governing-abelian}, their Artin classes restrict
to conjugation on $K$ and the identity on every $L_{q_i}$,
which agrees with the CRT congruences. These are precisely
the maximal-abelian compatibility conditions of
\citet[Theorem~1.4 and Corollary~1.6]{FT2025}.

That theorem gives a positive weighted asymptotic on any
fixed positive box of scale $B$, and hence
$\gg_D B^2/(\log B)^3$ prime tuples with all values
$O_D(B)$. Removing coincidences costs only $O_D(B)$.
Now $k\ll_D B^3$, and a fixed $k$ comes from at most
$3!$ ordered assignments of its three moving prime factors.
This proves the first bound in \eqref{eq-selmer-rankone-count}.
The fraction $p_3/b$ is reduced and determines $b,p_3$,
then $a=(p_3-b)/c$. Its height is $p_3\ll_D B$, so the
parameter map is injective and gives the second bound.
The exact local image is proved immediately below.
\end{proof}

\subsection{The marked local image at three}

The reduction filtration and the formal group at the origin are as in
\citet[II, \S4, pp.~62--65, especially Aside~4.4]{MilneEC2021}.
We carry out the residue-characteristic-three valuation and
differential calculations explicitly; the same method is used in
Proposition~\ref{prop-selmer-ranktwo-localization}.

\begin{proposition}\label{prop-selmer-rankone-localization}
The localization assertions of Theorem~\ref{thm-selmer-main-rankone}
hold with the full local groups. In particular these local
groups are already pro-three groups.
\end{proposition}
The minimal local model splits as its formal
group and rational three-torsion. The marked point becomes a formal
generator after subtracting $T_k$; the differential of $\phi$ transports
that generator to the companion formal subgroup.
\begin{proof}
Since $k\equiv-1\pmod9$, it is a cube of a unit in
$\Q_3$. Scaling by the square and cube of that unit reduces
the local groups to $A_1:y^2=x^3+16$ and
$C_1:y^2=x^3-432$. Their discriminant valuations are three
and nine, both below twelve, so the equations are minimal.
The singular residue point of $A_1$ is $(-1,0)$. It does
not lift to an integral local point: $x\equiv-1\pmod3$
gives $x^3+16\equiv6\pmod9$, whereas a $y$ divisible
by three has square zero modulo nine. Hence every local
point belongs to the identity component. Its nonsingular
residue group has three elements, generated by $T$.

For the formal parameter $z=-x/y$, the invariant differential
has integral coefficients. Its integral is $z$ plus terms
whose $z^j$ coefficient has denominator dividing $j$.
For $v_3(z)\geq1$ and $j\geq2$,
$jv_3(z)-v_3(j)>v_3(z)$. Thus the formal logarithm and
its inverse converge on $3\Z_3$, preserve valuation, and
give $A_{k,1}(\Q_3)\simeq3\Z_3$. Since $T_k$ has
order three and nontrivial reduction,
\begin{equation}\label{eq-selmer-local-A-split}
 A_k(\Q_3)=A_{k,1}(\Q_3)\oplus\langle T_k\rangle.
\end{equation}

In the identity used to construct $P$,
$v_3(u_0)=2$ and $v_3(v_0)=-1$. Equivalently
$v_3(x(P))=1$, $v_3(y(P)-4k)=3$, and
$v_3(y(P)+4k)=0$. The slope for adding $-T_k$ is
$(y(P)+4k)/x(P)$ of valuation $-1$. The addition formulas
give valuations $-2,-3$ for the coordinates of $P-T_k$.
Its formal parameter has valuation one and therefore
generates the entire formal group over $\Z_3$. Together
with the global completed basis $P,T_k$, this proves the
isomorphism onto \eqref{eq-selmer-local-A-split}.

Differentiating \eqref{eq-selmer-isogeny-phi}--\eqref{eq-selmer-isogeny-psi}
with $\omega=dx/(2y)$ gives
\[
 \phi^*\omega_{C_k}=\omega_{A_k},\qquad
 \psi^*\omega_{A_k}=3\omega_{C_k}.
\]
Thus $\phi$ is an isomorphism of formal groups and,
since it kills $T_k$, its entire local image is
$C_{k,1}(\Q_3)$. The local $\psi$ Kummer image is zero
by the first row of \eqref{eq-selmer-local-three}, so
$\psi:C_k(\Q_3)\to A_k(\Q_3)$ is surjective. Its
kernel has no nontrivial $\Q_3$-point, because it is
$\mu_3$, so it is an isomorphism of compact groups.
On the formal groups its image is $3A_{k,1}(\Q_3)$ by
the logarithm and differential formula. Therefore
\[
 C_k(\Q_3)/C_{k,1}(\Q_3)
 \simeq A_k(\Q_3)/(3A_{k,1}(\Q_3))\simeq(\Z/3)^2.
\]
Globally $C_k(\Q)=\phi A_k(\Q)$ and its completed
basis is $\phi P$. It generates the formal local group,
so localization is injective with exactly the asserted
image and cokernel. Proposition~\ref{prop-selmer-absolute-cohomology}
permits the cohomological formulation as well.
\end{proof}

\subsection{Equations with identified Jacobian actions}

\begin{proposition}[The two kinds of isogeny torsor]
\label{prop-selmer-identified-torsors}
For $t\in S_\psi(D)$, equation \eqref{eq-selmer-diagonal-descent}
represents its image in $\Sha(C_D)[\psi]$. For a nonzero
$\chi\in S_\phi(D)$, let $L/\Q$ be its cyclic cubic
field, choose $\sigma$ with $\chi(\sigma)=1$, and let
$0\ne\theta\in L$ have trace zero. Then
\begin{equation}\label{eq-selmer-norm-torsor}
 27DZ^3+N_{L/\Q}(U\theta+V\sigma\theta)=0
\end{equation}
is a torsor under $A_D$, with descent convention
$\sigma R=R+T_D$. These models are locally soluble
everywhere. They have a rational point exactly when their
Selmer class belongs to the corresponding rational Kummer
image.
\end{proposition}
The diagonal cubic torsors originate in \citet{Selmer1951}, and the
three-descent antecedents are
\citet[Theorem~3.1, pp.~7--9, and Theorem~4.1, pp.~9--11]{CP2015}.
Their second construction is expressed over the quadratic splitting
field; it is not the literal cyclic-cubic trace-zero equation displayed
here. The additional identification below gives explicit cyclic-field
coordinates and the translation cocycle, including its sign, for the
classes in the prescribed families.

The diagonal model is the multiplicative Kummer
cover. For a constant-character class, the trace-zero plane in its cyclic
cubic field gives a norm cubic; an explicit change of coordinates records
the translation cocycle and its sign.
\begin{proof}
For the first equation adjoin $\rho$ with $\rho^3=t$,
and put $u=\rho U/W$, $v=V/(\rho W)$.
It becomes $v^3-u^3=8D$, hence the Fermat cubic
$(v/2)^3+(-u/2)^3=D$. The descent automorphism
$(u,v)\mapsto(\zeta_3u,\zeta_3^{-1}v)$ has order three
and no fixed point on the smooth projective cubic: its
only projective eigenvectors are the coordinate axes,
none lying on the cubic. It is consequently translation
by a nonzero three-torsion point. Thus the Jacobian is
$C_D$, with kernel type $\mu_3$. The rational map to
$A_D$ already computed is the corresponding $\psi$-cover.
Its local and global solubility assertions are precisely
the Selmer and Kummer definitions.

For the second equation put
$\alpha=U\theta+V\sigma\theta$, $\beta=\sigma\alpha$,
and $\gamma=\sigma^2\alpha=-\alpha-\beta$. The linear
change of projective coordinates over $L$
\begin{equation}\label{eq-selmer-norm-change}
 [X:Y:W]=[12DZ:4D(\alpha+2\beta):\alpha]
\end{equation}
identifies \eqref{eq-selmer-norm-torsor} with
$Y^2W=X^3+16D^2W^3$, because the difference of the two
sides is
$-64D^2(27DZ^3+\alpha\beta\gamma)$.
The change is invertible. Indeed $\theta,\sigma\theta$
are a rational basis of the trace-zero plane: otherwise
$\sigma$ would have a rational eigenvalue on that plane,
which would be one, forcing a nonzero fixed trace-zero
element. The corresponding change to $\alpha,\beta$
is also invertible over $L$; a zero determinant would
make $\sigma\theta/\theta$ a rational cube root of one,
giving the same contradiction.

Translation by $T_D$ on the plane model is
\begin{equation}\label{eq-selmer-translation-matrix}
 [X:Y:W]\longmapsto
 [X:-Y/2+6DW:-Y/(8D)-W/2].
\end{equation}
The matrix has cube equal to the identity, preserves the
equation, and sends $O$ to $T_D$. The addition law on its
dense affine domain identifies it with translation, so
the equality holds everywhere. Write $f$ for
\eqref{eq-selmer-norm-change}. Applying $\sigma$ to its coefficients
replaces $\alpha,\beta$ by $\beta,-\alpha-\beta$ and gives
\[
 \sigma(f)=\tau_{-T_D}\circ f,
 \qquad
 \tau_{-T_D}[X:Y:W]
   =[X:-Y/2-6DW:Y/(8D)-W/2].
\]
The conjugated coordinate map and the point cocycle have
opposite signs. Indeed, for $R=f^{-1}(O)$,
$O=\sigma(f(R))=\sigma(f)(\sigma R)$, whence
$f(\sigma R)=T_D$ and $\sigma R=R+T_D$.
Thus the descended curve has precisely the asserted
cocycle. Translations act trivially on
the Jacobian, proving the Jacobian identification.
The solubility statements follow from the isogeny Kummer
sequence, and reversing $\chi$ reverses the action.
\end{proof}

\begin{remark}[Why the opposite classes need norm cubics]\label{rem-selmer-opposite-norm-cubics}
Every nonsingular diagonal cubic
$aU^3+bV^3+cW^3=0$ has Jacobian $C_{abc}$ \citep{Selmer1951}. To reduce it
to the preceding calculation, take $D=abc$,
$t=-a^2/b^2$, and in \eqref{eq-selmer-diagonal-descent} replace
$U$ by $-bU/a$, $V$ by $V$, and $W$ by $W/(2a)$.
The resulting equation is the original one divided by $b$.
Its Jacobian coefficient is therefore $-432(abc)^2$.
It cannot be isomorphic over $\Q$ to $A_D$: two short
$j=0$ equations are isomorphic only when their constant
coefficients differ by a rational sixth power, whose sign
is positive. Thus diagonal equations cannot replace the
norm cubics for nonzero classes on $A_D$.
\end{remark}

\section{A rank-two extension of the construction}
\label{sec-selmer-ranktwo}

Families of cubic twists of rank at least two are classical:
\citet[\S9 and Theorem~7, pp.~960--965]{StewartTop1995}
give the relevant sextic construction.
For $n=0$, the rank, the primary-group prescription, the six linear
forms, the fixed-prime Selmer basis and the twist count are due to
\citet[Theorems~A--B, Propositions~5.1 and~5.3]{WuZhu2026}.
Their rational Kummer basis and vanishing opposite Selmer group also
imply the completed bases in this case. Allowing fixed split primes
introduces an independent constant-character block, which prescribes
simultaneously nonzero primary groups on both curves. We also identify
the marked localization maps and the two types of torsor explicitly.
The following proof extends their construction using the two-direction
comparison already established.

\subsection{The fields and the complete two descents}

Extend Wu--Zhu's six-prime construction by the
fixed split-prime block. The complete descent has three independent
rational Kummer rows. The two governing pairings force the matching
upper bound, and the same prime-values theorem gives the counts.
The local generators are determined in the next proposition.
\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-ranktwo}]
Retain $r=2m$ and $u=2n$. For the empty case take
$H^-=K$, $H^+=\Q$ and empty pairing matrices.
Otherwise the fields exist by
Lemma~\ref{lem-selmer-supported-governing}.
The maximal abelian
extension of $K$ in $H^-$ is
$K(\sqrt[3]{q_1},\ldots,\sqrt[3]{q_r})$.
Valuations at $2,3,q_1,\ldots,q_r$ show that the classes
of these numbers are independent in $K^\times/K^{\times3}$.
For example, the valuation of $3$ at the prime above three
is two, which is nonzero modulo three. Consequently
\begin{equation}\label{eq-selmer-ranktwo-governing-group}
 \Gal(\widetilde H^-/K)=N_r\times\F_3^2,\qquad
 \Gal(\widetilde H^-/\Q)
       =(N_r\times\F_3^2)\rtimes\langle\iota\rangle,
\end{equation}
where $\iota$ negates the first Kummer coordinates and the
two added coordinates, and fixes the centre of $N_r$.
Indeed, an intersection with the elementary Kummer
extension would be an abelian quotient of $N_r$ and
therefore lie in the stated maximal abelian extension.
This proves the disjointness just used.

The odd-quotient argument in the proof of
Theorem~\ref{thm-selmer-main-rankone} applies to the two added
generators as well. It proves
$\widetilde H^-\cap H^+=\Q$ and
\begin{equation}\label{eq-selmer-ranktwo-abelian}
 \widetilde{\mathcal H}^{\rm ab}
       =K\prod_{i=1}^{u}L_{q_i}.
\end{equation}
The Artin classes \eqref{eq-selmer-ranktwo-artin} are thus
well-defined nonempty conjugacy classes. At $p_2$ they say
that every fixed $q_i$ and $3$ are cubes, while $2$ is
a noncube. At $p_3$ every fixed $q_i$ and $2$ are cubes,
while $3$ is a noncube. A change of the prime of $K$
over either rational prime reverses both Kummer
coordinates; it does not change the central coordinate
in $H^-$.

We compute the entire isogeny Selmer groups, not merely
subspaces. The moving primes have residues
\begin{equation}\label{eq-selmer-six-residues}
 (p_1,p_2,p_3,p_4,p_5,p_6)
           \equiv(5,4,4,5,5,5)\pmod9.
\end{equation}
Since $D\equiv1\pmod9$, this gives $k\equiv1\pmod9$.
At each fixed split prime the moving primes are
congruent to $(1,1,1,-1,-1,-1)$, all cubes.
Every other fixed factor is a cube there by hypothesis.
Thus all fixed-prime rows and all fixed columns of the
$\psi$-descent matrix vanish.

Only $p_2,p_3$ among the moving primes split in $K$.
Normalize the residue character at $p_2$ so that
$\chi_{p_2}(2)=1$; then $\chi_{p_2}(3)=0$ and
$\chi_{p_2}(c)=1$. If $t=\chi_{p_2}(a)$, its complete
row, including the own-prime coefficient, is
\[
 (t,t+2,t+1,t+1,t+2,t).
\]
For example, the own-prime coefficient is the negative
of the sum of the other five coefficients, namely
$-(5t+4)=t+2$ in $\F_3$.
At $p_3$, normalize $\chi_{p_3}(3)=1$; then
$\chi_{p_3}(2)=\chi_{p_3}(c)=0$. With
$w=\chi_{p_3}(a)$, its row is
\[
 (w,w,w+1,w,w+1,w+1).
\]
At three the local $\psi$ image is zero because $k$ is a
local cube. The six unit classes in
\eqref{eq-selmer-six-residues} have the same nonzero
coordinate modulo local cubes. Subtracting $t+1$ and
$w$ times this last row from the first and second rows
gives the complete matrix
\begin{equation}\label{eq-selmer-ranktwo-psi-matrix}
 [\,0_{3\times r}\mid M\,],\qquad
 M=
 \begin{pmatrix}
 2&1&0&0&1&2\\
 0&0&1&0&1&1\\
 1&1&1&1&1&1
 \end{pmatrix}.
\end{equation}
Its minor in columns $2,3,4$ is one, so
$s_\psi=r+6-3=r+3$.

The opposite candidate characters consist of the $u$
fixed characters, the conductor-nine character, and the
two characters of conductors $p_2,p_3$. The fixed
characters satisfy every local condition. Their values
at the moving primes are zero because those primes are
congruent to $\pm1$ modulo each fixed conductor. The
moving characters vanish on every fixed $q_i$ by their
cube prescriptions. Local Tate duality, including the
own-prime unit coefficient, makes the remaining
conditions the transpose of the three rows just
computed, after a nonzero rescaling of the conductor-nine
row. The rank is three. Therefore the three added
characters have zero coefficient in a Selmer class and
\begin{equation}\label{eq-selmer-ranktwo-phi-space}
 S_\phi(k)=\langle\chi_{q_1},\ldots,\chi_{q_u}\rangle,
 \qquad s_\phi=u.
\end{equation}
No local condition has been omitted: outside $3k$ it is
unramified, at two all odd units are cubes, at inert bad
primes the $\psi$ image is the full multiplicative cube
class group, and the preceding three rows treat all
remaining conditions.

\subsection*{Two points and the pairing blocks}

The two pairs in \eqref{eq-selmer-ranktwo-pairs} satisfy
\begin{equation}\label{eq-selmer-ranktwo-sums}
 u_P+v_P=-bp_5/30,\qquad
 u_Q+v_Q=-ca p_6/15.
\end{equation}
Direct multiplication, using $c=54000D$, gives
$u_Pv_P(u_P+v_P)=u_Qv_Q(u_Q+v_Q)=k$.
For any $uv(u+v)=k$ one has
\[
 \left(\frac{4k(2u+v)}v\right)^2
       -\left(\frac{4k}v\right)^3=16k^2,\qquad
 \frac{y(R(u,v))-4k}{k}=\frac{8u}{v}.
\]
This proves that $P,Q$ are rational points and computes
their Kummer classes without an unproved independence
assertion. The rows for
$\delta(-T_k)$, $\delta(P)/[k]$, and $\delta(Q)/[k]$
on the six moving primes are
\begin{equation}\label{eq-selmer-ranktwo-Kummer}
 R=
 \begin{pmatrix}
 1&1&1&1&1&1\\
 1&0&1&2&0&2\\
 0&2&2&1&1&0
 \end{pmatrix}.
\end{equation}
The entries on each fixed prime in these three rows
are $(1,1,0)^{\rm t}$. The minor in columns $1,2,5$
is one in $\F_3$. Hence the three rational Kummer
classes are independent and their span meets the
fixed-prime subspace only in zero. Since
$A_k(\Q)[3^\infty]=\langle T_k\rangle$, the free
rational rank is at least two.

Put $t_0=\prod_jp_j$. It is a local cube at every old
place dividing $6D$: its residue is $-1$ at a fixed
split prime, it is a unit at an inert fixed prime,
it is one modulo nine, and it is an odd unit at two.
At every new prime the fixed multiplicative classes
are local cubes and the fixed additive characters
are zero. Thus both directions of
Proposition~\ref{prop-selmer-pairing-comparison} apply.
The only nonzero old central coordinate among the
six Frobenius classes is $Z^-$ or $Z^+$ at $p_2$.
The auxiliary Kummer coordinates do not occur in the
old cochain blocks. The two fixed pairing matrices
at $k$ are consequently
\[
 B^-+\epsilon_\psi Z^-,
 \qquad B^++\epsilon_\phi Z^+.
\]
As in the rank-one construction, they are nondegenerate
for either value of either sign. Their ranks are $r$
and $u$. The pairing bound gives
\[
 \rk A_k(\Q)\le(r+3)+u-1-r-u=2.
\]
The two points give equality. Each fixed subspace
therefore maps bijectively to its isogeny Sha kernel,
and the exact defect formula makes the full primary
groups precisely \eqref{eq-selmer-ranktwo-primary}.
It also gives $C_k(\Q)=\phi A_k(\Q)$ and
$\psi C_k(\Q)=3A_k(\Q)$. The three rows
\eqref{eq-selmer-ranktwo-Kummer} are a basis of
$A_k(\Q)/3A_k(\Q)$, which proves
\eqref{eq-selmer-ranktwo-bases} by finite generation.
Proposition~\ref{prop-selmer-absolute-cohomology} identifies
these completions with the absolute cohomology groups.
Proposition~\ref{prop-selmer-identified-torsors} supplies all
the stated genus-one models.

The identities
$\lambda=(u_P+v_P)/v_P$ and
$\lambda(\lambda-1)=k/v_P^3$ give
\eqref{eq-selmer-ranktwo-lambda}; the usual square and
cube scaling identifies the marked point with $P$.

\subsection*{Prime values and distinctness}

Impose the displayed CRT conditions modulo $90D$.
All six forms have unit values at every prime dividing
this modulus. Their coefficient determinants have
prime factors only among $2,3,5$ and the divisors of
$D$: with the two coordinate forms removed, the four
slopes are $c,-c,-2c,-c/2$, and their differences
introduce only $2$ and $3$.
Consequently, for every prime $\ell\nmid90D$ the six
forbidden lines through the origin are distinct. Their
complement has
$(\ell-1)(\ell-5)>0$ elements, since $\ell\ge7$.
The system has no fixed prime divisor and has finite
complexity. All six values are positive on a fixed
two-dimensional cone, for instance on any positive
box with $b<(c/2)a$.

The maximal abelian field
\eqref{eq-selmer-ranktwo-abelian} checks the remaining
Artin compatibility. The primes $p_2,p_3$ are one
modulo three and split in $K$; the four others are two
modulo three and have conjugation on $K$. Every prime
is $\pm1$ modulo a fixed conductor $q_i$ and therefore
acts trivially on $L_{q_i}$. These agree exactly with
\eqref{eq-selmer-ranktwo-artin}. Theorem~1.4 and
Corollary~1.6 of \citet{FT2025} now give
$\gg_D B^2/(\log B)^6$ prime tuples in a fixed box of
scale $B$. Coincident prime values lie on finitely
many lines and cost $O_D(B)$ pairs.

Since $k\ll_D B^6$ and a fixed $k$ has at most $6!$
ordered assignments of its six moving prime factors,
the first estimate in \eqref{eq-selmer-ranktwo-count}
follows. The fraction in
\eqref{eq-selmer-ranktwo-lambda} is reduced. Its
numerator and denominator are each $O_D(B^2)$.
For a fixed reduced fraction there are at most two
choices for $b$ among its numerator prime factors
and at most two choices for $p_4$ among its denominator
prime factors; then $a=(p_4+b)/c$ is determined.
Thus its multiplicity is at most four, proving the
second estimate.
\end{proof}

\subsection{The two localization kernels}

\begin{proposition}\label{prop-selmer-ranktwo-localization}
In Theorem~\ref{thm-selmer-main-ranktwo}, let
\[
 \eta=\frac{\log_{A_k}(Q+T_k)}
            {\log_{A_k}(P-T_k)}\in\Z_3.
\]
The localization kernels in
\eqref{eq-selmer-ranktwo-bases} are, respectively,
\[
 \Z_3\bigl(Q+T_k-\eta(P-T_k)\bigr),\qquad
 \Z_3(\phi Q-\eta\phi P).
\]
The two images and the second cokernel are exactly
those stated in the theorem.
\end{proposition}
\begin{proof}
Because $k\equiv1\pmod9$, the same local minimal models
as in Proposition~\ref{prop-selmer-rankone-localization}
apply. The rational numbers defining $P$ satisfy
$v_3(u_P)=2$, $v_3(v_P)=-1$, and
$v_3(u_P+v_P)=-1$. Thus
$v_3(x(P))=1$, $v_3(y(P)-4k)=3$, and
$v_3(y(P)+4k)=0$. The addition formula gives formal
parameter of valuation one for $P-T_k$, exactly as
in that proposition. Hence $P-T_k$ generates the
formal group and $\log_{A_k}(P-T_k)$ generates
$3\Z_3$.

For $Q$, both $u_Q$ and $v_Q$ have valuation $-1$,
while their sum has valuation two. It follows that
$Q$ reduces to $-T_k$, so $Q+T_k$ belongs to the formal
group and the displayed $\eta$ lies in $\Z_3$.
The local group is the direct sum of the formal
group and $\langle T_k\rangle$. Therefore a combination
of the global completed basis vanishes locally
exactly when its torsion coordinate is zero and
its two formal logarithms cancel; this gives the
first asserted kernel and surjectivity.
The isogeny $\phi$ induces an isomorphism of formal
groups and preserves the ratio of these logarithms.
It kills $T_k$. Its image on the full local group
is the companion formal subgroup, whose quotient
is $(\Z/3)^2$ by
Proposition~\ref{prop-selmer-rankone-localization}. This
proves the second assertion and its kernel.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote the mathematics and most of the text; Claude Fable 5.2 (Anthropic) at effort max contributed to the introductory exposition of Section~1. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

\begingroup\raggedright\endgroup

\begin{thebibliography}{14}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Cassels(1964)]{Cassels1964}
J.~W.~S. Cassels.
\newblock Arithmetic on curves of genus {$1$}. {VI}. {T}he
  {T}ate--{\v S}afarevi{\v c} group can be arbitrarily large.
\newblock \emph{Journal f\"ur die reine und angewandte Mathematik},
  214/215:\penalty0 65--70, 1964.

\bibitem[{\c C}iperiani and Stix(2013)]{CS2013}
Mirela {\c C}iperiani and Jakob Stix.
\newblock Weil--Ch\^atelet divisible elements in Tate--Shafarevich groups {I}:
  The Bashmakov problem for elliptic curves over {$\mathbb Q$}.
\newblock \emph{Compositio Mathematica}, 149\penalty0 (5):\penalty0 729--753,
  2013.
\newblock \doi{10.1112/S0010437X12000747}.
\newblock URL
  \url{https://www.math.uni-frankfurt.de/~stix/research/preprints/CIPERIANI_STIX-bashmakoDivSha20120905.pdf}.

\bibitem[Cohen and Pazuki(2015)]{CP2015}
Henri Cohen and Fabien Pazuki.
\newblock Elementary $3$-descent with a $3$-isogeny.
\newblock \url{https://arxiv.org/abs/0903.4963v3}, version 3,
  30 June 2015. Definition 1.3 and Theorem 3.1.

\bibitem[Elkies and Rogers(2004)]{ER2004}
Noam~D. Elkies and Nicholas~F. Rogers.
\newblock Elliptic curves $x^3+y^3=k$ of high rank.
\newblock \url{https://arxiv.org/abs/math/0403116v1}, 6 March 2004.
  Section 3, p. 5.

\bibitem[Frei and Tinkov\'a(2027)]{FT2025}
Christopher Frei and Magdal\'ena Tinkov\'a.
\newblock Linear constellations in primes with arithmetic restrictions.
\newblock \emph{Mathematika}, 73(1), e70142, 2027.
\newblock \doi{10.1112/mtk.70142}. Published online 26 November 2026.
\newblock With an appendix by Christopher Frei, Joachim K\"onig, and
  Magdal\'ena Tinkov\'a. Theorem 1.4 and Corollary 1.6 also appear in
  \url{https://arxiv.org/abs/2408.17441v3}, version 3, 5 November 2025.

\bibitem[Koymans and Smith(2024)]{KS2024}
Peter Koymans and Alexander Smith.
\newblock Sums of rational cubes and the {$3$}-Selmer group, 2024.
\newblock URL \url{https://arxiv.org/pdf/2405.09311v1}.
\newblock arXiv version 1, submitted 15 May 2024; title-page date
  16 May 2024. Definition 2.2,
  Sections 4.1 and 4.3, Proposition 4.1.

\bibitem[Milne(2006)]{Milne2006}
James~S. Milne.
\newblock \emph{Arithmetic Duality Theorems}.
\newblock BookSurge, second edition, 2006.
\newblock URL \url{https://www.jmilne.org/math/Books/ADTnot.pdf}.

\bibitem[Milne(2020)]{MilneCFT2020}
James~S. Milne.
\newblock Class field theory, 2020.
\newblock URL \url{https://www.jmilne.org/math/CourseNotes/CFT.pdf}.
\newblock Version 4.03, 6 August 2020.

\bibitem[Milne(2021)]{MilneEC2021}
James~S. Milne.
\newblock \emph{Elliptic Curves}, second edition.
\newblock World Scientific, 2021.
\newblock II, \S4, pp.~62--65, especially Aside~4.4 in the author PDF.
\newblock URL \url{https://jmilne.org/math/Books/EC2.pdf}.

\bibitem[Satg\'e(1986)]{Satge1986}
Philippe Satg\'e.
\newblock Groupes de {S}elmer et corps cubiques.
\newblock \emph{Journal of Number Theory}, 23\penalty0 (3):\penalty0
  294--317, 1986.

\bibitem[Selmer(1951)]{Selmer1951}
Ernst~S. Selmer.
\newblock The {D}iophantine equation $ax^3+by^3+cz^3=0$.
\newblock \emph{Acta Mathematica}, 85:\penalty0 203--362, 1951.

\bibitem[Stewart and Top(1995)]{StewartTop1995}
C.~L. Stewart and J.~Top.
\newblock On ranks of twists of elliptic curves and power-free values of binary
  forms.
\newblock \emph{Journal of the American Mathematical Society}, 8\penalty0
  (4):\penalty0 943--973, 1995.
\newblock \doi{10.1090/S0894-0347-1995-1290234-5}.
\newblock URL \url{https://www.math.rug.nl/~top/StewartTop.pdf}.
\newblock Section 9, pp. 960--965; Theorem 7, p. 965.

\bibitem[van Beek and Fisher(2018)]{VBF2018}
Monique van Beek and Tom Fisher.
\newblock Computing the Cassels--Tate pairing on {$3$}-isogeny Selmer groups
  via cubic norm equations.
\newblock \emph{Acta Arithmetica}, 185\penalty0 (4):\penalty0 367--396, 2018.
\newblock URL \url{https://arxiv.org/pdf/1711.02432}.
\newblock Locators refer to the author preprint of 7 November 2017.

\bibitem[Wu and Zhu(2026)]{WuZhu2026}
Hongfeng Wu and Li~Zhu.
\newblock Rank-two twists of the Fermat cubic with {$3$}-primary
  Tate--Shafarevich group {$(\mathbb Z/3\mathbb Z)^{2m}$}, 2026.
\newblock URL \url{https://arxiv.org/abs/2611.29541v1}.
\newblock Version 1, November 22, 2026; Theorems A and B; Lemmas 6.1--6.2 and
  Corollary 6.3.

\end{thebibliography}
\end{document}